\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\RR}{\mathbb R}
\newcommand{\sT}{\mathsf T}
\newcommand{\sN}{\mathsf N}
\newcommand{\sE}{\mathsf E}
\newcommand{\sL}{\mathsf L}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\title{The face numbers of Tutte polytopes: a proof of a conjecture of Konvalinka and Pak}
\hypersetup{pdftitle={The face numbers of Tutte polytopes: a proof of a conjecture of Konvalinka and Pak},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 25 December 2026}
\maketitle
\begin{abstract}
The Tutte polytope $T_n(q,t)$ was introduced by Konvalinka and Pak, who showed that its volume is given by the Tutte polynomial of the complete graph $K_{n+1}$. They conjectured formulas for the numbers of its edges and of its two-dimensional faces for $0<q<1$ and $t>0$. We prove that $T_n(q,t)$ has $\sum_{k=0}^n\sum_{j\ge0}\binom k{2j}\binom{k-j}d$ faces of dimension $d$ for all $n$ and $d$. The conjectured formulas are the cases $d=1$ and $d=2$. The proof encodes the faces by words that are accepted by an automaton with two states. The result is formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $n\ge0$, $0<q<1$, and $t>0$. The \emph{Tutte polytope} $T_n(q,t)\subset\RR^n$ of Konvalinka and Pak \cite{kp} is given by the inequalities $x_n\ge1-q$ and
\begin{equation}\label{eq:def}
 q\,x_i\le q(1+t)\,x_{i-1}-t(1-q)(1-x_{j-1})\qquad(1\le j\le i\le n),
\end{equation}
where $x_0=1$. Konvalinka and Pak proved that its volume is $t^n\,T_{K_{n+1}}(1+q/t,1+t)/n!$, where $T_{K_{n+1}}$ is the Tutte polynomial of the complete graph on $n+1$ nodes. They computed the numbers of faces of $T_n(q,t)$ for $n\le10$ and stated a conjecture for the numbers of edges and of two-dimensional faces \cite[Conjecture~12.1]{kp}. We determine all face numbers. Let $f_d(n)$ be the number of faces of dimension $d$ of $T_n(q,t)$. We count the polytope itself as a face, but not the empty set.

\begin{theorem}\label{thm:main}
Let $0<q<1$, $t>0$, and $n,d\ge0$. Then
\[
 f_d(n)=\sum_{k=0}^n\sum_{j\ge0}\binom k{2j}\binom{k-j}d .
\]
\end{theorem}

In particular, the face numbers do not depend on $q$ and $t$. The conjecture of Konvalinka and Pak is the following corollary. The stated ranges of $n$ are best possible in the sense that for $n=0$ and $n=1$, respectively, the formulas do not give integers.

\begin{corollary}\label{cor:conj}
Let $0<q<1$ and $t>0$. The polytope $T_n(q,t)$ has $3(n-1)2^{n-2}+1$ edges if $n\ge1$, and it has $2^{n-5}(9n^2-29n+38)-1$ faces of dimension two if $n\ge2$.
\end{corollary}
\begin{proof}
Let $g_d(k)=\sum_j\binom k{2j}\binom{k-j}d$, so that $f_d(n)=\sum_{k=0}^ng_d(k)$. The sums of $1$, $i$, and $i(i-1)$, each multiplied by $\binom ki$, over the even numbers $i$ are $2^{k-1}$ for $k\ge1$, $k2^{k-2}$ for $k\ge2$, and $k(k-1)2^{k-3}$ for $k\ge3$. With $i=2j$ we have $k-j=\frac{2k-i}2$ and
\[
 \binom{k-j}2=\frac{(2k-i)(2k-2-i)}8=\frac{4k(k-1)-(4k-3)i+i(i-1)}8 .
\]
So $g_1(k)=3k\,2^{k-3}$ for $k\ge2$ and $g_2(k)=k(9k-11)2^{k-6}$ for $k\ge3$. Moreover, $f_1(1)=g_1(0)+g_1(1)=1$ and $f_2(2)=g_2(0)+g_2(1)+g_2(2)=1$, which agrees with the formulas in the corollary. The differences of these formulas for $n$ and $n-1$ are $g_1(n)$ and $g_2(n)$. This proves the corollary by induction on $n$.
\end{proof}

For $d=0$ the theorem gives $2^n$ vertices, which is known from \cite{kp}. For $d=n-1$ and $n\ge1$ it gives $\frac{n(n+1)}2+1$ facets. The polytope has dimension $n$, since $f_n(n)=1$, and it is defined by $\frac{n(n+1)}2+1$ inequalities, so each of them defines a facet. The formula in Theorem~\ref{thm:main} agrees with all numbers in the table for $n\le10$ in \cite[Section~12.4]{kp}. It is equivalent to the generating function
\begin{equation}\label{eq:gf}
 \sum_{n,d\ge0}f_d(n)\,x^dz^n=\frac{1-yz}{(1-z)\,(1-2yz+y(y-1)z^2)},\qquad y=1+x.
\end{equation}

\medskip
\noindent\emph{Outline.} In Section~\ref{sec:coord} we change the coordinates. Then the active inequalities at a point depend only on the places where the running minimum of the coordinates is attained. In Section~\ref{sec:words} we encode the faces by words with four letters, and we find the dimension of a face from its word. In Section~\ref{sec:count} we count the words. Section~\ref{sec:lean} describes the formalization.

\section{Coordinates and active inequalities}\label{sec:coord}
Let $a=1+t$ and $c=t(1-q)/q$, so $a>1$ and $c>0$. Let $u_i=x_i-(1-q)$ for $0\le i\le n$. Then $u_0=q$. We substitute $x_i=u_i+1-q$ in \eqref{eq:def} and divide by $q$. The constant terms cancel, and with $j$ in place of $j-1$ the polytope is given by
\begin{equation}\label{eq:u}
 u_n\ge0,\qquad u_i\le a\,u_{i-1}+c\,u_j\quad(0\le j<i\le n),\qquad\text{where }u_0=q.
\end{equation}
For a point $u$ of the polytope let $A(u)$ be the set of the inequalities in \eqref{eq:u} that are active at $u$, that is, that hold with equality. We use the following standard facts on polyhedra; see for example \cite[Chapter~2]{ziegler}. The nonempty faces correspond bijectively to the sets $A(u)$, where $u$ runs through the points of the polytope: the face of $A(u)$ is the set of all points of the polytope at which the inequalities in $A(u)$ are active. The dimension of this face is the dimension of the space of the solutions of the corresponding homogeneous linear equations. Here these are the equations $v_i=a\,v_{i-1}+c\,v_j$ for the active inequalities of this form, where $v_0=0$, and the equation $v_n=0$ if $u_n\ge0$ is active.

\begin{lemma}\label{lem:zero}
For every point $u$ of the polytope there is a number $k$ with $0\le k\le n$ such that $u_0,\dots,u_k$ are positive and $u_{k+1}=\dots=u_n=0$.
\end{lemma}
\begin{proof}
By \eqref{eq:u} with $j=i-1$ we have $u_i\le(a+c)u_{i-1}$. So $u_{i-1}<0$ implies $u_i<0$. Since $u_n\ge0$, all $u_i$ are nonnegative. If $u_{i-1}=0$, then $0\le u_i\le0$. Since $u_0>0$, this proves the lemma.
\end{proof}

Let $u$ and $k$ be as in Lemma~\ref{lem:zero}. We determine the active inequalities that involve the zeros. If $k<n$, then $u_n\ge0$ is active. The inequalities for $u_{k+1}=0$ are not active, because their right-hand sides are positive. For $i>k+1$ the inequality $u_i\le a\,u_{i-1}+c\,u_j$ reads $0\le c\,u_j$, and it is active if and only if $j>k$. So the active inequalities for $u_{k+1},\dots,u_n$ depend only on $k$, and the other elements of $A(u)$ are inequalities for $u_1,\dots,u_k$ and depend only on $u_0,\dots,u_k$.

Conversely, $k$ is determined by $A(u)$. We have $k=n$ if and only if $u_n\ge0$ is not active. Suppose that $k<k'<n$, where $k'$ belongs to a point $u'$. Then the inequality $u_{k'+1}\le a\,u_{k'}+c\,u_{k+1}$ is active at $u$, but not at $u'$. So $A(u)\ne A(u')$.

If $k<n$, then the homogeneous equations contain $v_n=0$ and $v_i=(a+c)v_{i-1}$ for $k+1<i\le n$. They give $v_{k+1}=\dots=v_n=0$, and then all the equations for $v_{k+1},\dots,v_n$ hold. So the dimension of the face is the dimension of the solution space of the equations for $v_1,\dots,v_k$.

Let $U_k$ be the set of the sequences $(u_0,\dots,u_k)$ of positive numbers with $u_0=q$ that satisfy \eqref{eq:u} for $i\le k$. Every such sequence can be extended by zeros to a point of the polytope. For $u\in U_k$ we also write $A(u)$ for the set of the active inequalities. We have shown that
\begin{equation}\label{eq:sum}
 f_d(n)=\sum_{k=0}^n\bigl|\{A(u):u\in U_k,\ \text{the solution space of }A(u)\text{ has dimension }d\}\bigr| .
\end{equation}

\section{Words}\label{sec:words}
Let $u\in U_k$. For $0\le i\le k$ let $M_i\subseteq\{0,\dots,i\}$ be the set of the indices at which $u_0,\dots,u_i$ attain their minimum $\mu_i$. We have $M_0=\{0\}$. Let $1\le i\le k$. The inequalities for $u_i$ in \eqref{eq:u} say that $u_i\le a\,u_{i-1}+c\,\mu_{i-1}$. If this is an equality, then the active inequalities for $u_i$ are those with $j\in M_{i-1}$, and otherwise there are none. Note that
\begin{equation}\label{eq:big}
 a\,u_{i-1}+c\,\mu_{i-1}>u_{i-1}\ge\mu_{i-1} .
\end{equation}
We assign to the index $i$ one of four letters:
\begin{itemize}
\item $\sT$ (tight) if $u_i=a\,u_{i-1}+c\,\mu_{i-1}$; then $M_i=M_{i-1}$ by \eqref{eq:big};
\item $\sN$ (nothing) if $\mu_{i-1}<u_i<a\,u_{i-1}+c\,\mu_{i-1}$; then $M_i=M_{i-1}$;
\item $\sE$ (equal) if $u_i=\mu_{i-1}$; then $M_i=M_{i-1}\cup\{i\}$;
\item $\sL$ (lower) if $u_i<\mu_{i-1}$; then $M_i=\{i\}$.
\end{itemize}
This gives a word $w$ of length $k$, and the sets $M_i$ and $A(u)$ depend only on $w$. We write $M_i(w)$ and $A(w)$. By \eqref{eq:big} every word of length $k$ occurs: we can choose $u_1,u_2,\dots$ one after the other. But different words can have the same set $A(w)$, because the set $M_{i-1}$ is only visible if the letter $i$ is $\sT$.

We call a word \emph{admissible} if after every letter $\sE$ or $\sL$ there is a later letter $\sT$, and there is no $\sL$ between this letter and the next $\sT$. In other words, the first letter from $\{\sT,\sL\}$ behind an $\sE$ or an $\sL$ exists and is $\sT$.

\begin{lemma}\label{lem:adm}
For every word $w$ there is exactly one admissible word $w'$ of the same length with $A(w)=A(w')$.
\end{lemma}
\begin{proof}
\emph{Existence.} Suppose that $w$ is not admissible. Then it has a letter $\sE$ or $\sL$ at some place $i$ such that there is no $\sT$ behind $i$ before the next $\sL$, or before the end of the word if there is no $\sL$ behind $i$. We replace the letter at $i$ by $\sN$. This changes the sets $M_i,M_{i+1},\dots$ only up to the next $\sL$, and no letter $\sT$ uses these sets. So $A(w)$ does not change. The number of letters $\sE$ and $\sL$ decreases, so after finitely many steps we get an admissible word.

\emph{Uniqueness.} Let $v\ne w$ be admissible words of length $k$, and let $i$ be the first place where they differ. Then $M_{i-1}(v)=M_{i-1}(w)$, and we call this set $M$. It is a nonempty subset of $\{0,\dots,i-1\}$. If exactly one of the letters at $i$ is $\sT$, then exactly one of the sets $A(v)$ and $A(w)$ contains inequalities for $u_i$. Otherwise at least one of the two letters is $\sE$ or $\sL$, and we may assume that this is the letter of $v$. Let $s$ be the place of the next $\sT$ in $v$. There is no $\sL$ in $v$ between $i$ and $s$, so $M_{s-1}(v)\cap\{0,\dots,i\}$ is $M\cup\{i\}$ if the letter is $\sE$ and $\{i\}$ if it is $\sL$. If $A(v)=A(w)$, then $w$ has the letter $\sT$ at $s$ and $M_{s-1}(w)=M_{s-1}(v)$. If $w$ has a letter $\sL$ between $i$ and $s$, then $M_{s-1}(w)\cap\{0,\dots,i\}=\emptyset$. Otherwise this intersection is $M$, $M\cup\{i\}$, or $\{i\}$ if the letter of $w$ at $i$ is $\sN$, $\sE$, or $\sL$, respectively. The four sets $\emptyset$, $M$, $M\cup\{i\}$, and $\{i\}$ are different, and the letters of $v$ and $w$ at $i$ are different. This is a contradiction.
\end{proof}

\begin{lemma}\label{lem:dim}
Let $w$ be an admissible word. The dimension of the solution space of $A(w)$ is the number of the letters $\sN$ and $\sL$ in $w$.
\end{lemma}
\begin{proof}
Let $k$ be the length of $w$, and write $M_i=M_i(w)$. The solutions are the vectors $(v_1,\dots,v_k)$ such that, with $v_0=0$, we have $v_i=a\,v_{i-1}+c\,v_j$ for all $i$ with the letter $\sT$ and all $j\in M_{i-1}$. We show that the coordinates at the letters $\sN$ and $\sL$ can be chosen arbitrarily and determine the solution.

Let $v$ be a solution. If the letter at $i$ is $\sT$, then $v_i$ is determined by the coordinates before it. Suppose that the letter at $i$ is $\sE$, and let $s$ be the place of the next $\sT$. Since $w$ is admissible, there is no $\sL$ between $i$ and $s$, so $M_{i-1}\cup\{i\}\subseteq M_{s-1}$. The equations for $v_s$ and $c\ne0$ show that $v_j$ is the same number for all $j\in M_{s-1}$. So $v_i=v_j$ for $j\in M_{i-1}$, and $v_i$ is determined.

Conversely, let numbers for the letters $\sN$ and $\sL$ be given. We define $v_1,\dots,v_k$ one after the other such that $v_j$ has the same value $m_i$ for all $j\in M_i$. For $i=0$ this is true with $m_0=0$. We use the given number for $\sN$ and $\sL$, we put $v_i=m_{i-1}$ for $\sE$, and we put $v_i=a\,v_{i-1}+c\,m_{i-1}$ for $\sT$. In all cases $v$ is constant on $M_i$, and all equations hold.
\end{proof}

By \eqref{eq:sum} and Lemmas~\ref{lem:adm} and~\ref{lem:dim}, $f_d(n)$ is the number of the admissible words of length at most $n$ with exactly $d$ letters from $\{\sN,\sL\}$. For example, for $n=2$ these are the empty word, $\sT$, $\sT\sT$, and $\sE\sT$ for $d=0$; $\sN$, $\sT\sN$, $\sN\sT$, and $\sL\sT$ for $d=1$; and $\sN\sN$ for $d=2$. They correspond to the four vertices, the four edges, and the polygon $T_2(q,t)$ itself.

\section{Counting}\label{sec:count}
Let $\alpha_k(x)$ be the sum of $x^{d(w)}$ over the admissible words $w$ of length $k$, where $d(w)$ is the number of letters $\sN$ and $\sL$. Let $\beta_k(x)$ be the corresponding sum over the words $w$ of length $k$ such that $\sE w$ is admissible. The definition of an admissible word gives the following rules.
\begin{itemize}
\item The words $\sT w$ and $\sN w$ are admissible if and only if $w$ is admissible. The words $\sE w$ and $\sL w$ are admissible if and only if $\sE w$ is admissible.
\item The word $\sE\sT w$ is admissible if and only if $w$ is admissible. The words $\sE\sN w$ and $\sE\sE w$ are admissible if and only if $\sE w$ is admissible. The word $\sE\sL w$ is never admissible.
\end{itemize}
So with $y=1+x$ we have $\alpha_0=1$, $\beta_0=0$, and
\begin{equation}\label{eq:rec}
 \alpha_{k+1}=y\,\alpha_k+y\,\beta_k,\qquad\beta_{k+1}=\alpha_k+y\,\beta_k .
\end{equation}

\begin{lemma}\label{lem:closed}
For all $k\ge0$ we have
\[
 \alpha_k=\sum_{0\le2j\le k}\binom k{2j}y^{k-j},\qquad\beta_k=\sum_{0\le2j+1\le k}\binom k{2j+1}y^{k-1-j} .
\]
\end{lemma}
\begin{proof}
For $k=0$ this is clear. Suppose that it holds for $k$. By \eqref{eq:rec} the coefficient of $y^{k+1-j}$ in $\alpha_{k+1}$ is $\binom k{2j}+\binom k{2j-1}=\binom{k+1}{2j}$, and the coefficient of $y^{k-j}$ in $\beta_{k+1}$ is $\binom k{2j}+\binom k{2j+1}=\binom{k+1}{2j+1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The number $f_d(n)$ is the coefficient of $x^d$ in $\sum_{k=0}^n\alpha_k$. By Lemma~\ref{lem:closed} and the binomial theorem for $(1+x)^{k-j}$, the coefficient of $x^d$ in $\alpha_k$ is $\sum_j\binom k{2j}\binom{k-j}d$.
\end{proof}

We eliminate $y\beta_k=\alpha_{k+1}-y\alpha_k$ from \eqref{eq:rec} and get $\alpha_{k+2}=2y\,\alpha_{k+1}-y(y-1)\,\alpha_k$ with $\alpha_0=1$ and $\alpha_1=y$. So $\sum_{k\ge0}\alpha_kz^k=(1-yz)/(1-2yz+y(y-1)z^2)$, and division by $1-z$ gives \eqref{eq:gf}.

\section{The formal proof}\label{sec:lean}
The Lean files are in the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}, commit \texttt{215046ac76334ba07336c9b30177ed14b91f9f43}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. The definition of the polytope and Theorem~\ref{thm:main} are as follows, with some symbols written in ASCII.
{\small
\begin{verbatim}
def tuttePolytope (n : Nat) (q t : Real) : Set (Fin n -> Real) :=
  {x | 1 - q <= (Fin.cons 1 x : Fin (n + 1) -> Real) (Fin.last n) /\
    forall i : Fin n, forall j : Fin (n + 1), j <= i.castSucc ->
      q * x i <=
        q * (1 + t) * (Fin.cons 1 x : Fin (n + 1) -> Real) i.castSucc
        - t * (1 - q) * (1 - (Fin.cons 1 x : Fin (n + 1) -> Real) j)}

theorem card_faces (n d : Nat) {q t : Real}
    (hq : 0 < q) (hq1 : q < 1) (ht : 0 < t) :
    {F | IsExposed Real (tuttePolytope n q t) F /\ F.Nonempty /\
      finrank Real (vectorSpan Real F) = d}.ncard =
    sum k in Finset.range (n + 1), sum j in Finset.range (k + 1),
      k.choose (2 * j) * (k - j).choose d
\end{verbatim}
}
The sequence \texttt{Fin.cons 1 x} is $(x_0,x_1,\dots,x_n)$ with $x_0=1$. The index \texttt{i} of \texttt{x} starts with $0$, so \texttt{x i} is $x_{i+1}$, and \texttt{j} stands for $j-1$ in \eqref{eq:def}. The faces are the nonempty exposed subsets, that is, the nonempty sets of the points of the polytope at which some linear function attains its maximum. The dimension is the dimension of the span of the differences of points. The theorem \path{isExposed_iff_isExtreme} shows that the faces are also the nonempty convex extreme subsets. Corollary~\ref{cor:conj} is given by the theorems \path{card_edges} and \path{card_two_faces}. The remarks on facets and the generating function \eqref{eq:gf} are not formalized.

The formal proof follows the proof above. The facts on polyhedra in Section~\ref{sec:coord} are proved in \path{Proofs/PolyFace.lean}; the count of faces by active sets is \path{PolyFace.ncard_faces}. Lemma~\ref{lem:zero} is \path{zeros}. Lemma~\ref{lem:adm} is contained in \path{exists_word}, \path{exists_path}, and \path{D_inj}, Lemma~\ref{lem:dim} in \path{finrank_code}, and Lemma~\ref{lem:closed} in \path{gp_eq}. The file \path{Proofs/Check/TutteFaces.lean} compares the formula with the table in \cite{kp} and prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

We searched for earlier proofs on 25 December 2026 (arXiv, Zenodo, GitHub, and the web) and did not find any. We also searched the available texts of papers that cite \cite{kp}, and none of them treats \cite[Conjecture~12.1]{kp}. We could not read all of these papers.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}